\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\eps}{\varepsilon}

\newcommand{\clip}{\operatorname{clip}}
\newcommand{\Val}{\operatorname{Val}}
\newcommand{\Reg}{\operatorname{Reg}}

\title{Replicable Prediction with Expert Advice:\\ Regret of Order $\sqrt T$ at Fixed Replicability}
\hypersetup{pdftitle={Replicable Prediction with Expert Advice: Regret of Order sqrt(T) at Fixed Replicability},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
An online learner is adversarially $\rho$-replicable if, run twice with the same internal randomness on two independent samples of the same sequence of time-varying cost distributions, it takes the same action in every round with probability at least $1-\rho$. For prediction with $n$ experts over $T$ rounds, the regret bounds known for this model are of order $T^{5/6}$ and, more recently, of order $\sqrt T$ times logarithmic factors in $T$; whether regret $O(\sqrt T)$ is possible for fixed $\rho$ was stated as an open question. We give a learner with expected regret at most $C\rho^{-4}\sqrt T$ for two experts and $O(n^8\log(2n)\,\rho^{-4}\sqrt T)$ for $n$ experts, on every fixed cost sequence and with no logarithm of $T$. Together with the classical lower bound, the optimal regret is $\Theta(\sqrt T)$ for every fixed $n\ge2$ and $\rho$. The learner redraws its action at random times, at a rate proportional to the variation that the cost path has accumulated since the last redraw. This variation is measured on dyadic windows with a penalty that decreases geometrically in the scale, so that randomness is spent per unit of variation and not per round. The result is asymptotic: the constant $C$ is about $10^{14}$, and the dependence on $n$ and $\rho$ is worse than in the previous best bound, which carries factors $\log T$. The horizon is known, the feedback is full information, and the adversary is oblivious.
\end{abstract}

\section{Introduction}

Replicability asks that an algorithm, run on two independent data sets from the same source with the same internal randomness, returns the same output with high probability~\cite{ilps}. The paper~\cite{src} brings this notion to online learning with changing distributions. An oblivious adversary fixes one distribution of cost vectors for every round; the learner is \emph{adversarially $\rho$-replicable} if its whole sequence of actions agrees on two independent samples, up to probability $\rho$. At the same time its regret has to be small on every fixed cost sequence. (Precise definitions are in Section~\ref{sec:model}.)

For prediction with $n$ experts, the paper~\cite{src} gives a learner whose regret is $\widetilde O(T^{5/6}\ln^{5/6}(n)\,\rho^{-1/3})$ and the lower bounds $\min\{\Omega(\sqrt T/\rho),T/64\}$ for $n=2$ and $\min\{\Omega(\sqrt{T\log n}/\rho),T/64\}$ for general $n$. The conference version~\cite{srcconf} has the same rates. Both versions state the open question to prove an $\omega(\sqrt T)$ lower bound for a fixed value of $\rho$, say $1/100$, in the experts setting, or to design a $\rho$-replicable algorithm with regret $O(\sqrt T)$.

Two recent works come close to the second alternative. The manuscript~\cite{near} gives regret $O_{n,\rho}(\sqrt T\log^{7/2}(2T))$ for fixed $n$ and $\rho$. The note~\cite{eff} gives, for all $n\ge2$ and $T\ge1$, regret at most
\begin{equation}\label{eq:prev}
\min\Big\{T,\ \frac{110\,\sqrt T\,\log_2(2n)\sqrt{\log(4T)\log(4nT)}}{\rho^3}\Big\},
\end{equation}
which is $\sqrt T\log T$ up to a constant at fixed $n$ and $\rho$. Both leave the strict bound $O(\sqrt T)$ at fixed $n$ and $\rho$ open. We give such a bound.

\begin{theorem}[Two experts]\label{thm:two}
Let $C=1.4\cdot10^{14}$. For every $\rho\in(0,1]$ and every known horizon $T\ge1$ there is a learner for two experts that is adversarially $\rho$-replicable and whose expected regret is at most $C\rho^{-4}\sqrt T$ on every fixed cost sequence in $([0,1]^2)^T$.
\end{theorem}

\begin{theorem}[$n$ experts]\label{thm:n}
For every $n\ge2$, $\rho\in(0,1]$ and every known horizon $T\ge1$ there is a learner for $n$ experts that is adversarially $\rho$-replicable and whose expected regret is at most $2^8C\,n^8\log_2(2n)\,\rho^{-4}\sqrt T$ on every fixed cost sequence in $([0,1]^n)^T$, with $C$ as in Theorem~\ref{thm:two}.
\end{theorem}

\begin{corollary}\label{cor:theta}
For every fixed $n\ge2$ and $\rho\in(0,1]$, the smallest worst-case expected regret of an adversarially $\rho$-replicable learner for $n$ experts with known horizon $T$ is $\Theta(\sqrt T)$ as $T\to\infty$. In particular, for fixed $n$ and $\rho$ there is no $\omega(\sqrt T)$ lower bound.
\end{corollary}

Table~\ref{tab:bounds} compares the upper bounds.

\begin{table}[h]
\centering
\begin{tabular}{lll}
\toprule
Source & Regret bound & Order in $T$ at fixed $n,\rho$\\
\midrule
\cite{src,srcconf} & $\widetilde O(T^{5/6}\ln^{5/6}(n)\,\rho^{-1/3})$ & $T^{5/6}$, times logarithms\\
\cite{near} & $O_{n,\rho}(\sqrt T\log^{7/2}(2T))$ & $\sqrt T\log^{7/2}T$\\
\cite{eff} (previous best bound) & expression~\eqref{eq:prev} & $\sqrt T\log T$\\
\midrule
Theorem~\ref{thm:two}, $n=2$ & $C\rho^{-4}\sqrt T$ & $\sqrt T$\\
Theorem~\ref{thm:n}, $n\ge2$ & $O(n^8\log(2n)\,\rho^{-4}\sqrt T)$ & $\sqrt T$\\
\bottomrule
\end{tabular}
\caption{Upper bounds on the regret of adversarially $\rho$-replicable learners with $n$ experts.}
\label{tab:bounds}
\end{table}

\paragraph{Scope and limits.}
The new point is the strict rate $\sqrt T$, with no logarithm of $T$, for fixed $n$ and $\rho$. In the other parameters our bound is weaker than~\eqref{eq:prev}: it has $n^8\log(2n)$ in place of a polylogarithmic factor in $n$, and $\rho^{-4}$ in place of $\rho^{-3}$. The constant is enormous, so the result is asymptotic. For $n=2$ our bound is below the trivial bound $T$ only if $\sqrt T>C\rho^{-4}$, and it is below~\eqref{eq:prev} only if $\log T$ exceeds a quantity of order $10^{12}/\rho$. For all practical horizons the learner of~\cite{eff} has the better guarantee. The horizon is known, the costs lie in $[0,1]^n$ and are fully observed, and the adversary is oblivious with independent rounds. Regret is in expectation over the learner's randomness. The learner uses real-valued random numbers and exact arithmetic. Unknown horizons, bandit feedback, online linear optimization, adaptive adversaries, distributions that are dependent across rounds, and regret bounds with high probability are not treated.

\paragraph{Ideas.}
With two experts, everything depends on the path $S_t$ of the cumulative cost difference. A replicable learner has to decide rarely, and with thresholds that are blurred at a scale larger than the difference between the two samples, which is of order $\sqrt T$. The learner of this paper works in epochs. At the start of an epoch it draws an action at random, with a bias given by the current value of $S_t$ relative to a width $h$ of order $\sqrt T$. The epoch ends at a random time, and the rate at which it ends is proportional to the growth of a \emph{variation clock}. The clock is the largest total size of the increments of $S$ over disjoint dyadic windows since the start of the epoch, where a window of length $T2^{-a}$ is charged a penalty of order $h2^{-a/4}$. No logarithm of $T$ appears, for three reasons. First, the penalties $2^{-a/4}$ have a bounded sum over all scales $a$, and so do the ratios of noise to penalty. Second, randomness is spent per unit of variation of the path, so that no union bound over the rounds is needed. Third, every redraw is paid for by variation of the path, which allows the widths to grow geometrically.

If the path has large variation, the epochs alone may have large regret. This is offset by a second rule, which is played with probability $\rho/4$ and which gains from the variation.

\paragraph{Relation to earlier constructions.}
The following ingredients are taken from~\cite{near}: a rare compensating branch that offsets a variation term in the regret, the use of the prediction rule of Cover~\cite{cover} in this branch, a width that grows with the variation, and the tournament over $n$ experts with the comparison of whole paths to their most likely values (Lemma~\ref{lem:modal}). A compensating branch, with a different rule, is also used in~\cite{eff}. The variation clock with its scale penalties, the restart of the clock on fresh data after every redraw, and the regret accounting by returning epochs (Section~\ref{sec:reward}) are what removes the logarithms here.

\paragraph{Lower bounds.}
The bounds are consistent with the known lower bounds. Besides those of~\cite{src}, the note~\cite{eff} proves for every $n\ge2$ and $T^{-1/2}\le\rho\le0.06$ the lower bound $10^{-4}\min\{\sqrt T/\rho^2,\,T^{3/4}/\sqrt\rho\}$, and for $\rho\le1/4$ a lower bound of order $\min\{T,\sqrt T(\log_2n)^{3/2}/\rho\}$; for $n$ a power of two and suitable $T$ the latter rate is shown first in~\cite{sep}. So at fixed $n$, for $\rho\le0.06$ and large $T$, the dependence on $\rho$ lies between $\rho^{-2}$ and, by~\eqref{eq:prev} and Theorem~\ref{thm:n}, $\rho^{-3}\log T$ or $\rho^{-4}$.

\section{Model}\label{sec:model}

There are $n$ experts and $T$ rounds, and $T$ is known. In round $t$ the learner picks an expert $a_t\in\{1,\dots,n\}$, pays $c_t(a_t)$ and then sees the whole cost vector $c_t\in[0,1]^n$. The action $a_t=a_t(c_1,\dots,c_{t-1},R)$ is a function of the earlier cost vectors and of a random \emph{tape} $R$, which consists of independent uniform random variables and does not depend on the costs. For a cost sequence $c=(c_1,\dots,c_T)$ the (expected) regret is
\[
\Reg(c)=\E_R\Big[\sum_{t=1}^Tc_t(a_t)\Big]-\min_{1\le i\le n}\sum_{t=1}^Tc_t(i).
\]
A \emph{product law} is a distribution $P=D_1\times\dots\times D_T$ on cost sequences, with arbitrary distributions $D_t$ on $[0,1]^n$. The learner is \emph{adversarially $\rho$-replicable} if for every product law $P$, for independent $c,c'\sim P$ and a common tape $R$ independent of both,
\[
\Pr\big[a_t(c_1,\dots,c_{t-1},R)=a_t(c'_1,\dots,c'_{t-1},R)\ \text{ for all }t\le T\big]\ \ge\ 1-\rho .
\]
These are the definitions of~\cite{src}.

\paragraph{Two experts.}
For $n=2$ put $x_t=c_t(2)-c_t(1)\in[-1,1]$ and $S_t=x_1+\dots+x_t$, and let $A_t=+1$ if expert~$1$ is played in round $t$ and $A_t=-1$ otherwise. The cost of round $t$ is $\frac12(c_t(1)+c_t(2)-A_tx_t)$, and the smaller total cost is $\frac12\sum_t(c_t(1)+c_t(2))-\frac12|S_T|$. Hence, with the \emph{reward} $G=\sum_tA_tx_t$,
\begin{equation}\label{eq:regG}
\Reg(c)=\tfrac12\big(|S_T|-\E_RG\big).
\end{equation}

\paragraph{Horizon.}
Let $T'$ be the smallest power of two with $T'\ge T$, so that $T'<2T$. A learner for horizon $T'$ is used for horizon $T$ by appending rounds with zero costs. This does not change the regret, and a product law is extended to a product law, so replicability is kept. In Sections~\ref{sec:learner} to~\ref{sec:rep} we therefore assume $T=2^M$.

\section{The learner for two experts}\label{sec:learner}

\paragraph{Dyadic windows.}
For a scale $a\in\{0,\dots,M\}$ let $g_a=T2^{-a}$. The dyadic windows of scale $a$ are the sets $I=(kg_a,(k+1)g_a]$ of rounds, $0\le k<2^a$. For a window $I=(r,s]$ let $S_I=S_s-S_r$ be the increment of $S$ on $I$. A family of disjoint dyadic windows may contain windows of different scales. We write $(z)_+=\max\{z,0\}$, and $\clip(z)$ for the point of $[-1,1]$ closest to $z$.

\paragraph{Parameters.}
Let
\[
\beta_0=\frac\rho4,\quad\lambda=\frac{\beta_0}{1-\beta_0}\le\frac13,\quad\beta=\frac{\lambda}{33}\le\frac1{99},\quad\kappa=\beta^2,\quad\zeta=\frac\beta{64},\quad C_1=1.3\cdot10^6,
\]
\[
H=\frac{C_1\sqrt T}{\zeta\kappa\rho},\qquad h_j=H(1+\kappa)^j,\qquad b_j=\beta h_j\qquad(j=0,1,2,\dots).
\]
Clearly $h_j\ge b_j\ge2$. For a width $h\in\{h_0,h_1,\dots\}$ and a scale $a$ put
\[
P_a=\zeta h2^{-a/4},\qquad l_a=8\cdot2^{a/8},\qquad \nu_a(s)=\frac{P_a}{l_a}\ln\big(1+e^{l_a(|s|/P_a-1)}\big).
\]
The function $\nu_a$ is a smooth version of $(|s|-P_a)_+$. We write $\nu(S_J)$ for $\nu_a(S_J)$ if $J$ has scale $a$; the width $h$ is always clear from the context.

\begin{lemma}\label{lem:nu}
The function $\nu_a$ is even, positive, $1$-Lipschitz and increasing in $|s|$. Moreover, $|s|-P_a\le\nu_a(s)\le|s|+\nu_a(0)$ and $\nu_a(0)\le P_ae^{-8}/8$, and $|\nu_a'(s)|\le(l_a/P_a)\,\nu_a(s)$ for $s\ne0$.
\end{lemma}

\begin{proof}
With $u=e^{l_a(|s|/P_a-1)}$ the derivative in $|s|$ is $u/(1+u)\in(0,1)$. The lower bound is $\ln(1+e^y)\ge y$, and the upper bound follows from the Lipschitz property. Further, $\nu_a(0)\le(P_a/l_a)e^{-l_a}$ and $l_a\ge8$. The last claim is $u/(1+u)\le\ln(1+u)$.
\end{proof}

\paragraph{The variation clock.}
For a dyadic window $I$ let $\Val(I)$ be the maximum of $\sum_J\nu(S_J)$ over families of disjoint dyadic windows $J\subseteq I$. The clock with start $s$ and width $h$ is
\[
c_s=0,\qquad c_t=\max\sum_J\nu(S_J)\quad(t>s),
\]
where the maximum is over families of disjoint dyadic windows $J\subseteq(s,t]$. The clock value $c_t$ depends on $x_{s+1},\dots,x_t$, $s$ and $h$ only, and it is nondecreasing in $t$. (Up to the end of Section~\ref{sec:rep} the costs enter through $x_t$ only, so there is no conflict with the notation for cost vectors.)

\paragraph{The relay.}
The relay proceeds in epochs $j=0,1,\dots$. Epoch $j$ starts at a time $\tau_j$, with $\tau_0=0$, and has the deterministic width $h_j$. In all rounds $t>\tau_j$ of the epoch it plays the same action,
\[
A_t=+1\quad\text{if }\theta_j<\clip(S_{\tau_j}/h_j),\qquad A_t=-1\quad\text{otherwise},
\]
where $\theta_j$ is uniform on $[-1,1]$. The mean of this action is $\alpha_j=\clip(S_{\tau_j}/h_j)$. The clock $c_t$ is run with start $\tau_j$ and width $h_j$. After each round $t$ with $\tau_j<t<T$ the epoch ends, and we speak of a \emph{trigger} at $t$, if $U_t<p_t$, where
\begin{equation}\label{eq:pt}
p_t=q\Big(\frac{c_t}{b_j}\Big)\cdot\frac{c_t-c_{t-1}}{b_j},\qquad q(z)=\min\{1,(4z-1)_+\},
\end{equation}
and $U_t$ is uniform on $[0,1]$. Then $\tau_{j+1}=t$. All $\theta_j$ and $U_t$ are independent and part of the tape. If there is no further trigger, the epoch ends at $T$. We show in Lemma~\ref{lem:jump} that $p_t\le1$. The triggers do not depend on the variables $\theta_j$. The relay is causal: whether round $t$ ends an epoch depends on $x_1,\dots,x_t$, and this affects actions from round $t+1$ on.

\paragraph{The compensating rule.}
Let
\begin{equation}\label{eq:VF}
w=\frac{\zeta H}{2\sqrt T}=\frac{C_1}{2\kappa\rho},\qquad\pi_a=w\sqrt T\,2^{-a/4}=\tfrac12\zeta H2^{-a/4},
\end{equation}
and for $0\le s\le t\le T$ let $V(s,t]$ be the maximum of $\sum_J(|S_J|-\pi_{a(J)})_+$ over families of disjoint dyadic windows $J\subseteq(s,t]$, where $a(J)$ is the scale of $J$. Put
\[
V_t=V(0,t],\qquad F=\max\{|S_T|,V_T\},\qquad Q=F-|S_T|\ge0 .
\]
Regard $F=F(x_1,\dots,x_T)$ as a function on $[-1,1]^T$, and let
\[
\Phi_t(x_1,\dots,x_t)=\E F(x_1,\dots,x_t,\sigma_{t+1},\dots,\sigma_T)
\]
with independent fair signs $\sigma_i\in\{\pm1\}$. The compensating rule plays $A_t\in\{\pm1\}$ with mean
\begin{equation}\label{eq:cover}
m_t=\tfrac12\big(\Phi_t(x_1,\dots,x_{t-1},+1)-\Phi_t(x_1,\dots,x_{t-1},-1)\big),
\end{equation}
using a fresh uniform variable of the tape in every round.

\paragraph{The full learner.}
With probability $\beta_0$, decided once by the tape at the start, the learner plays the compensating rule in all rounds. Otherwise it plays the relay in all rounds.

\section{Facts about one epoch}

In this section we fix the sequence $x_1,\dots,x_T$, a start $s<T$ and a width $h=h_j$, and write $b=\beta h$. The clock is run from $s$ with width $h$. The epoch ends at $e$, which is the time of the first trigger, or $T$ if there is none. Only the variables $U_t$, $t>s$, are random. We use
\begin{equation}\label{eq:sumP}
2\sum_{a\ge0}2^{-a/4}\le12.6,\qquad\text{so}\qquad2\sum_{a=0}^MP_a\le12.6\,\zeta h=\tfrac{12.6}{64}\,b\le0.2\,b .
\end{equation}

\begin{lemma}\label{lem:range}
For $s\le r\le t\le T$ there is a family of disjoint dyadic windows in $(r,t]$ with $\sum_J\nu(S_J)\ge|S_t-S_r|-0.2b$. In particular $|S_t-S_s|\le c_t+0.2b$.
\end{lemma}

\begin{proof}
The maximal dyadic windows inside $(r,t]$ partition $(r,t]$, and there are at most two of every scale. By Lemma~\ref{lem:nu} and~\eqref{eq:sumP}, $\sum_J\nu(S_J)\ge\sum_J|S_J|-2\sum_aP_a\ge|S_t-S_r|-0.2b$.
\end{proof}

\begin{lemma}\label{lem:jump}
$0\le c_t-c_{t-1}\le b$ for $s<t\le T$.
\end{lemma}

\begin{proof}
Take a family that attains $c_t$. If no window of it contains $t$, then $c_t=c_{t-1}$. Otherwise one window $I=(r,t]$ contains $t$, and the other windows lie in $(s,r]$ and have total value $c_t-\nu(S_I)$. Lemma~\ref{lem:range} gives a family in $(r,t-1]$ of value at least $|S_{t-1}-S_r|-0.2b\ge|S_I|-1-0.2b$. Together with the other windows it is admissible for $c_{t-1}$. Hence $c_{t-1}\ge c_t-\nu(S_I)+|S_I|-1-0.2b$. As $\nu(S_I)\le|S_I|+\nu_a(0)$ with $\nu_a(0)\le\zeta he^{-8}/8\le0.01b$, the increase is at most $1+0.21b\le b$, because $b\ge2$.
\end{proof}

\begin{lemma}\label{lem:tail}
Let $X$ be the sum of $p_t$ over $s<t<e$. Then $\Pr(X\ge y)\le e^{-y}$ for all $y\ge0$, and
\[
c_{e-1}\le b(\tfrac12+X),\qquad c_e\le b(\tfrac32+X),\qquad|S_e-S_s|\le b(1.2+X).
\]
Consequently $\E(c_e/b)\le\frac52$, $\E(c_e/b)^2\le\frac{29}4$ and $\E(S_e-S_s)^2\le5.84\,b^2$.
\end{lemma}

\begin{proof}
The numbers $p_t$ are deterministic for a fixed path. If $X\ge y$, then there was no trigger up to the first time $m$ with $\sum_{s<t\le m}p_t\ge y$, which has probability $\prod_{s<t\le m}(1-p_t)\le e^{-y}$. (If there is no such $m<T$, the probability is $0$.) Hence $\E X\le1$ and $\E X^2\le2$.

If $c_t\ge b/2$, then $p_t=(c_t-c_{t-1})/b$. Let $m$ be the first time with $c_m\ge b/2$. If $m\ge e$ then $c_{e-1}\le b/2$. Otherwise $c_{e-1}=c_{m-1}+\sum_{t=m}^{e-1}(c_t-c_{t-1})\le b/2+bX$. The bound on $c_e$ follows from Lemma~\ref{lem:jump}. By Lemma~\ref{lem:range}, $|S_e-S_s|\le1+|S_{e-1}-S_s|\le1+c_{e-1}+0.2b\le b(1.2+X)$, since $b\ge2$. The moments are at most $\frac32+1$, $\frac94+3+2$ and $1.44+2.4+2$.
\end{proof}

\begin{lemma}\label{lem:paid}
If the epoch ends with a trigger at $e$, then $(s,e]$ contains disjoint dyadic windows with $\sum_J(|S_J|-\frac12P_{a(J)})_+\ge b/8$.
\end{lemma}

\begin{proof}
A trigger requires $p_e>0$, hence $c_e>b/4$. By Lemma~\ref{lem:nu}, $\nu_a(s)\le(|s|-P_a/2)_++\nu_a(P_a/2)$. There are at most $2^a$ windows of scale $a$, and $\nu_a(P_a/2)\le(P_a/l_a)e^{-l_a/2}$, so
\[
\sum_a2^a\nu_a(P_a/2)\le\frac{\zeta h}8\sum_{a\ge0}2^{5a/8}e^{-4\cdot2^{a/8}}\le\frac{\zeta h}8\cdot0.18\le0.03\,\zeta h .
\]
(The value of the series is $0.1791\ldots$; the terms with $a\ge40$ contribute less than $10^{-40}$.) For a family that attains $c_e$ we get $\sum_J(|S_J|-\frac12P_{a(J)})_+\ge\frac b4-\frac{0.03}{64}b\ge\frac b8$.
\end{proof}

\section{Regret for two experts}\label{sec:reward}

Fix the sequence $x_1,\dots,x_T$.

\subsection{Reward of the relay}

\begin{lemma}\label{lem:V}
For $0\le s\le t\le T$ we have $V_s\le|S_t|+Q+0.1\beta H$.
\end{lemma}

\begin{proof}
Unions of families in adjacent intervals are admissible, so $V_T\ge V_s+V(t,T]$. As in Lemma~\ref{lem:range}, $V(t,T]\ge|S_T-S_t|-2\sum_a\pi_a$, and $2\sum_a\pi_a\le\frac{12.6}2\zeta H\le0.1\beta H$. Since $V_T\le F=|S_T|+Q$, we get $V_s\le|S_T|+Q-|S_T-S_t|+0.1\beta H\le|S_t|+Q+0.1\beta H$.
\end{proof}

\begin{lemma}[Relay]\label{lem:relay}
The expected reward of the relay satisfies $\E G\ge|S_T|-\lambda Q-H$.
\end{lemma}

\begin{proof}
For $h>0$ let $\Psi_h(s)=s^2/(2h)$ if $|s|\le h$ and $\Psi_h(s)=|s|-h/2$ otherwise. Then $\Psi_h'(s)=\clip(s/h)$ is $1/h$-Lipschitz, $\Psi_h$ is nonincreasing in $h$, and $\Psi_h(s)\ge|s|-h/2$. If epoch $j$ takes place, let $\tau_{j+1}$ be its end (equal to $T$ for the last epoch) and $D_j=S_{\tau_{j+1}}-S_{\tau_j}$. The expected reward given all $U_t$ is $\sum_j\alpha_jD_j$, and
\begin{equation}\label{eq:huber}
\alpha_jD_j\ \ge\ \Psi_{h_j}(S_{\tau_{j+1}})-\Psi_{h_j}(S_{\tau_j})-\frac{D_j^2}{2h_j}.
\end{equation}

\emph{Returning epochs.} Call epoch $j$ \emph{returning} if $|S_t|\le h_j$ for some $t$ with $\tau_j\le t\le T$. As the sequence is fixed, this is a function of $\tau_j$ alone. Epoch $0$ is returning because $S_0=0$. Let $j^*$ be the last returning epoch and $h^*=h_{j^*}$.

Consider an epoch $j$ that is not returning. From $\tau_j$ on, $S$ stays outside $[-h_j,h_j]$, and it does not change its sign, because its steps are at most $1<h_j$. So $\alpha_j$ is this sign, $\Psi_{h_j}$ is affine on the relevant side, and $\alpha_jD_j=\Psi_{h_j}(S_{\tau_{j+1}})-\Psi_{h_j}(S_{\tau_j})=|S_{\tau_{j+1}}|-|S_{\tau_j}|$. For the epochs after $j^*$ this gives a total reward of exactly $|S_T|-|S_{\tau_{j^*+1}}|$. For $j\le j^*$ we use~\eqref{eq:huber}, without the error term if $j$ is not returning. Since $\Psi_{h_j}\ge\Psi_{h_{j+1}}$, the sum over $j\le j^*$ telescopes, with $\Psi_{h_0}(S_0)=0$:
\begin{equation}\label{eq:tele}
\sum_j\alpha_jD_j\ \ge\ \Psi_{h^*}(S_{\tau_{j^*+1}})+|S_T|-|S_{\tau_{j^*+1}}|-\sum_{j\text{ ret.}}\frac{D_j^2}{2h_j}\ \ge\ |S_T|-\frac{h^*}2-\sum_{j\text{ ret.}}\frac{D_j^2}{2h_j}.
\end{equation}

\emph{The error terms.} The index $j^*$ depends on later triggers, but whether epoch $j$ takes place and is returning is determined by $U_t$, $t\le\tau_j$. Given these, the variables $U_t$ with $t>\tau_j$ are still independent and uniform, and Lemma~\ref{lem:tail} gives $\E[D_j^2\mid\tau_0,\dots,\tau_j]\le5.84\,\beta^2h_j^2$. Therefore
\begin{equation}\label{eq:err}
\E\sum_{j\text{ ret.}}\frac{D_j^2}{2h_j}\ \le\ 3\beta^2\,\E\sum_{j\text{ ret.}}h_j\ \le\ 3\beta^2\,\E\sum_{j\le j^*}h_j .
\end{equation}

\emph{The width $h^*$.} Every epoch $i<j^*$ ends with a trigger. As $\pi_a\le\frac12\zeta h_i2^{-a/4}$, Lemma~\ref{lem:paid} gives $V(\tau_i,\tau_{i+1}]\ge b_i/8$. These intervals are disjoint. With a time $t\ge\tau_{j^*}$ such that $|S_t|\le h^*$, Lemma~\ref{lem:V} yields
\[
\frac18\sum_{i<j^*}b_i\ \le\ V_{\tau_{j^*}}\ \le\ h^*+Q+0.1\beta H .
\]
Since $h_{i+1}-h_i=\kappa h_i=\beta b_i$,
\[
h^*=H+\beta\sum_{i<j^*}b_i\ \le\ H+8\beta(h^*+Q+0.1\beta H).
\]
Because $\beta\le1/99$, solving for $h^*$ gives, for every outcome of the variables $U_t$,
\begin{equation}\label{eq:hstar}
h^*\le1.09\,H+9\beta Q .
\end{equation}

\emph{Conclusion.} We have $\sum_{j\le j^*}h_j=h^*+(h^*-H)/\beta^2$. By~\eqref{eq:tele}, \eqref{eq:err} and~\eqref{eq:hstar} the loss $|S_T|-\E G$ is at most
\[
\E\Big[\frac{h^*}2+3(h^*-H)+3\beta^2h^*\Big]\le3.501\,(1.09H+9\beta Q)-3H\le H+33\beta Q=H+\lambda Q .\qedhere
\]
\end{proof}

\subsection{Reward of the compensating rule}

\begin{lemma}[Compensating rule]\label{lem:cover}
The rule~\eqref{eq:cover} is well defined, and its expected reward satisfies $\E G\ge|S_T|+Q-2\sqrt T$.
\end{lemma}

\begin{proof}
$F$ is a maximum of $|S_T|$ and of finitely many sums $\sum_J(|S_J|-\pi_{a(J)})_+$ over disjoint windows. Each of these is convex, and $1$-Lipschitz in every coordinate, because a coordinate occurs in at most one window. So $F$ has both properties, and so does $\Phi_t$. Hence $|m_t|\le1$. Convexity in the last coordinate gives
\[
\Phi_t(x_1,\dots,x_t)\le\tfrac{1+x_t}2\Phi_t(\dots,+1)+\tfrac{1-x_t}2\Phi_t(\dots,-1)=\Phi_{t-1}(x_1,\dots,x_{t-1})+m_tx_t .
\]
Summing over $t$ yields $\E G=\sum_tm_tx_t\ge F(x)-\E F(\sigma)$, where $F(x)=|S_T|+Q$.

It remains to show $\E F(\sigma)\le2\sqrt T$. For fair signs $\E|S_T|\le\sqrt T$. By Hoeffding's inequality~\cite{hoeff}, for a window $I$ of scale $a$,
\[
\E(|S_I|-\pi_a)_+\le2\int_{\pi_a}^\infty e^{-u^2/(2g_a)}\,du\le\frac{2g_a}{\pi_a}\,e^{-\pi_a^2/(2g_a)} .
\]
Here $2^ag_a/\pi_a=\sqrt T\,2^{a/4}/w$ and $\pi_a^2/(2g_a)=w^22^{a/2}/2$. Since $V_T$ is at most the sum of $(|S_I|-\pi_a)_+$ over all dyadic windows and $w\ge4$,
\[
\E V_T\le\sqrt T\cdot\frac2w\sum_{a\ge0}2^{a/4}e^{-w^22^{a/2}/2}\le\sqrt T\sum_{a\ge0}2^{a/4}e^{-8\cdot2^{a/2}}\le\sqrt T .
\]
For the last step use $ye^{-8y}\le e^{-7y}$ with $y=2^{a/2}\ge1+a/3$. As $F\le|S_T|+V_T$, the claim follows.
\end{proof}

\subsection{Regret of the full learner}

By Lemmas~\ref{lem:relay} and~\ref{lem:cover} and the identity $(1-\beta_0)\lambda=\beta_0$, the terms with $Q$ cancel:
\[
\E G\ \ge\ (1-\beta_0)(|S_T|-\lambda Q-H)+\beta_0(|S_T|+Q-2\sqrt T)\ \ge\ |S_T|-H-2\beta_0\sqrt T .
\]
By~\eqref{eq:regG} the regret is at most $\frac12H+\beta_0\sqrt T$. Since $\lambda\ge\rho/4$,
\[
H=\frac{64\,C_1\sqrt T}{\beta^3\rho}=\frac{64\cdot33^3\,C_1\sqrt T}{\lambda^3\rho}\le\frac{64^2\cdot33^3\,C_1\sqrt T}{\rho^4}\le1.92\cdot10^{14}\,\rho^{-4}\sqrt T .
\]
For a general horizon this is applied with $T'<2T$, so the regret is at most $\sqrt2\,(0.96\cdot10^{14}+1)\,\rho^{-4}\sqrt T\le1.4\cdot10^{14}\,\rho^{-4}\sqrt T$. This is the regret bound of Theorem~\ref{thm:two}.

\section{Replicability for two experts}\label{sec:rep}

Let $x$ and $x'$ be the difference sequences of two independent samples of a product law. Then $x$ and $x'$ are independent with the same distribution, and each has independent coordinates. Quantities of the second run carry a prime. Both runs use the same tape, so they choose the same branch.

\subsection{One epoch}

\begin{lemma}[Stability of the triggers]\label{lem:stab}
Fix a start $s<T$ and a width $h=h_j$. Run the clock from $s$ with width $h$ on $x$ and on $x'$, with common variables $U_t$, $t>s$. The probability that the first triggers of the two runs differ (in time, or because only one run has a trigger) is at most $5.95\cdot10^5\,\sqrt T/(\zeta h)$.
\end{lemma}

\begin{proof}
Let $b=\beta h$. For every scale $a$ let $Z_a$ be the maximum of $|S_I-S'_I|/\sqrt{g_a}$ over the dyadic windows $I\subseteq(s,T]$ of scale $a$ (and $Z_a=0$ if there are none), and put
\[
\eps_a=\frac{l_aZ_a\sqrt{g_a}}{P_a}=\frac{8\sqrt T}{\zeta h}\,2^{-a/8}Z_a,\qquad e_a=\max_{a'\ge a}\eps_{a'} .
\]

\emph{Comparison of the clocks.} First fix $x$ and $x'$ and assume $e_0\le1$. By Lemma~\ref{lem:nu} the function $\ln\nu_a$ is $(l_a/P_a)$-Lipschitz, so $e^{-\eps_a}\nu(S_J)\le\nu(S'_J)\le e^{\eps_a}\nu(S_J)$ for every window $J\subseteq(s,T]$ of scale $a$. Such two-sided bounds are preserved by sums and maxima. A window $I$ of scale $a$ contains only windows of scales $a'\ge a$, hence $e^{-e_a}\Val(I)\le\Val'(I)\le e^{e_a}\Val(I)$, and similarly $e^{-e_0}c_t\le c'_t\le e^{e_0}c_t$. As $e^z-1\le2z$ for $0\le z\le1$,
\begin{equation}\label{eq:clockdiff}
|\Val(I)-\Val'(I)|\le2e_a\Val(I),\qquad|c_t-c'_t|\le2e_0c_t .
\end{equation}

\emph{Increments of the clock.} For a dyadic window $I$ with $|I|>1$ and halves $I_1,I_2$ let $d_I=\Val(I)-\Val(I_1)-\Val(I_2)\ge0$, and let $d_I=\Val(I)$ if $|I|=1$. We claim
\begin{equation}\label{eq:incr}
c_t-c_{t-1}=\sum_{I\subseteq(s,t],\ I\text{ ends at }t}d_I .
\end{equation}
Every dyadic window in $(s,t]$ lies in a maximal one, so $c_t$ is the sum of $\Val$ over the maximal dyadic windows in $(s,t]$. The dyadic windows in $(s,t]$ that end at $t$ form a chain $\{t\}=I^0\subset I^1\subset\dots\subset I^m$, in which $I^{i-1}$ is the right half of $I^i$. The left halves of $I^1,\dots,I^m$ are maximal dyadic windows in $(s,t-1]$, and the remaining maximal windows of $(s,t-1]$ are, together with $I^m$, the maximal windows of $(s,t]$. So $c_t-c_{t-1}=\Val(I^m)-\sum_{i=1}^m\Val(\text{left half of }I^i)$, and this telescopes to $\sum_{i=0}^md_{I^i}$.

By~\eqref{eq:clockdiff} and $\Val(I_1)+\Val(I_2)\le\Val(I)$ we have $|d_I-d'_I|\le4e_a\Val(I)$ for a window of scale $a$. Write $\delta_t=c_t-c_{t-1}$. For fixed $a$ the windows of scale $a$ in $(s,r]$ are disjoint, so their values $\Val(I)$ sum to at most $c_r$. Therefore, for every $r$,
\begin{equation}\label{eq:incdiff}
\sum_{s<t\le r}|\delta_t-\delta'_t|\le4\Big(\sum_{a}e_a\Big)c_r .
\end{equation}

\emph{Comparison of the triggers.} Let $e$ be the time of the first trigger in either run, and $e=T$ if there is none. The first triggers differ only if $U_e$ lies between $p_e$ and $p'_e$ and $e<T$. The event $\{e\ge t\}$ is determined by $U_r$, $r<t$, so for fixed $x,x'$
\[
\Pr(\text{triggers differ})=\sum_{s<t<T}\Pr(e\ge t)\,|p_t-p'_t|=\E\sum_{s<t\le e,\,t<T}|p_t-p'_t| .
\]
Here $p_t=q(c_t/b)\delta_t/b$, and $q$ is $4$-Lipschitz with values in $[0,1]$, so
\[
|p_t-p'_t|\le q\Big(\frac{c'_t}b\Big)\frac{|\delta_t-\delta'_t|}b+\Big|q\Big(\frac{c_t}b\Big)-q\Big(\frac{c'_t}b\Big)\Big|\frac{\delta_t}b\le\frac{|\delta_t-\delta'_t|}b+\frac{8e_0c_t}b\cdot\frac{\delta_t}b .
\]
Summing over $t\le e$ with~\eqref{eq:incdiff} and $\sum_{t\le e}\delta_t=c_e$ gives at most $4(\sum_ae_a)\,c_e/b+8e_0(c_e/b)^2$. Now $c_e$ is the clock of the first run at a time that is not later than the end of its own epoch, and the clock is nondecreasing. So the moment bounds of Lemma~\ref{lem:tail} apply, and
\begin{equation}\label{eq:68}
\Pr(\text{triggers differ}\mid x,x')\le10\sum_ae_a+58e_0\le68\sum_ae_a\le68\sum_a(a+1)\eps_a .
\end{equation}
The last step uses $e_a\le\sum_{a'\ge a}\eps_{a'}$. If $e_0>1$, the right-hand side is larger than $1$ and~\eqref{eq:68} holds trivially.

\emph{Averaging.} The variables $x_t-x'_t$ are independent with mean $0$. By Hoeffding's lemma $x_t-\E x_t$ and $x'_t-\E x'_t$ are sub-Gaussian with variance proxy $1$, so $S_I-S'_I$ is sub-Gaussian with variance proxy $2g_a$. The maximum over at most $2^a$ windows and two signs satisfies $\E Z_a\le\sqrt{4\ln(2^{a+1})}=2\sqrt{(a+1)\ln2}$. Taking expectations in~\eqref{eq:68},
\[
\Pr(\text{triggers differ})\le\frac{68\cdot8\sqrt T}{\zeta h}\sum_{a\ge0}2\sqrt{\ln2}\,(a+1)^{3/2}2^{-a/8}\le\frac{68\cdot8\cdot1093\,\sqrt T}{\zeta h},
\]
because the value of the series is $1092.32\ldots$. Finally $68\cdot8\cdot1093<5.95\cdot10^5$.
\end{proof}

\subsection{All epochs}

Suppose both runs play the relay. For $j\ge0$ let $E_j$ be the event that both runs have an epoch $j$, that $\tau_i=\tau'_i$ for all $i\le j$, and that the actions of the two runs in epoch $i$ are equal for all $i<j$. The event $E_0$ always holds. If the action sequences of the two runs are not equal, there is an index $j$ such that $E_j$ holds and
\begin{enumerate}
\item[(a)] the actions of epoch $j$ differ, or
\item[(b)] the first triggers after $\tau_j$ differ in the two runs.
\end{enumerate}
Indeed, if $E_j$ holds and neither (a) nor (b) occurs, then either both runs have the same next trigger and $E_{j+1}$ holds, or there is no further trigger and the action sequences are equal. Epochs have length at least $1$, so there are at most $T$ of them.

\emph{Event} (a). The variable $\theta_j$ is independent of $E_j$ and of the samples, so given these the actions differ with probability $\frac12|\clip(S_{\tau_j}/h_j)-\clip(S'_{\tau_j}/h_j)|\le\max_t|S_t-S'_t|/(2h_j)$. The process $S_t-S'_t$ is a martingale whose increments have variance at most $2$. By Doob's inequality the expected maximum is at most $2\sqrt{2T}$. So the probability of $E_j$ and (a) is at most $\sqrt{2T}/h_j$.

\emph{Event} (b). For fixed $s<T$ the event $E_j\cap\{\tau_j=s\}$ is determined by $x_t,x'_t,U_t$ with $t\le s$ and by $\theta_i$ with $i<j$. These are independent of $x_t,x'_t,U_t$ with $t>s$. The clocks of epoch $j$ depend on $x_t$ or $x'_t$ with $t>s$ only, and on the deterministic width $h_j$. Hence
\[
\Pr(E_j\text{ and (b)})=\sum_{s<T}\Pr(E_j,\tau_j=s)\,\Pr(\text{first triggers after $s$ with width $h_j$ differ})\le\frac{5.95\cdot10^5\sqrt T}{\zeta h_j}
\]
by Lemma~\ref{lem:stab}. The different levels $S_{\tau_j}$ and $S'_{\tau_j}$ of the two runs enter only through the actions, that is, through (a).

\emph{Sum.} Since $\zeta<1/6000$, the two bounds add up to at most $5.96\cdot10^5\sqrt T/(\zeta h_j)$. With $\sum_{j\ge0}1/h_j=(1+\kappa)/(\kappa H)$, the relay runs differ with probability at most
\[
5.96\cdot10^5\cdot\frac{(1+\kappa)\sqrt T}{\zeta\kappa H}\le\frac{6\cdot10^5}{C_1}\,\rho\le\frac\rho2 .
\]
The full learner fails to replicate with probability at most $\beta_0+(1-\beta_0)\frac\rho2\le\frac{3\rho}4<\rho$. This completes the proof of Theorem~\ref{thm:two}. \qed

\section{More than two experts}

Let $K=\lceil\log_2n\rceil$ and $N=2^K$, so $N<2n$. Add $N-n$ copies of expert~$1$; whenever a copy is chosen, expert~$1$ is played. The regret is unchanged. Equal choices among the $N$ experts give equal actions, and a product law stays a product law, so replicability carries over as well.

Arrange the $N$ experts as the leaves of a complete binary tree of depth $K$. Every node $v$ outputs a path $O_v=(O_v(1),\dots,O_v(T))$ of experts below $v$. A leaf always outputs its own expert. An inner node $v$ with children $L$ and $R$ runs its own copy of the learner of Theorem~\ref{thm:two}, with a replicability parameter $\rho_v$ and an independent tape $R_v$. The two experts of this copy are the children, with costs $c_t(O_L(t))$ and $c_t(O_R(t))$ in round $t$; and $O_v(t)$ is $O_L(t)$ or $O_R(t)$, according to the choice of the copy. The learner plays $O_{\mathrm{root}}(t)$. It is causal, because $O_v(t)$ depends on $c_1,\dots,c_{t-1}$ only and all costs are observed.

\begin{lemma}[Regret]\label{lem:treeregret}
Let $B_k$ be an upper bound for the regret of the copies at depth $k$, $0\le k<K$. For every fixed cost sequence the regret of the tree learner is at most $B_0+\dots+B_{K-1}$.
\end{lemma}

\begin{proof}
For a path $O$ let $c(O)=\sum_tc_t(O(t))$. Given the tapes below $v$, the costs seen by the copy at $v$ are a fixed sequence, and $R_v$ is independent of it. So $\E c(O_v)\le\E\min\{c(O_L),c(O_R)\}+B_k\le\min\{\E c(O_L),\E c(O_R)\}+B_k$ if $v$ has depth $k$. Follow this from the root to the best leaf.
\end{proof}

For the replicability let $c,c'$ be independent samples of a product law, let $O_v,O'_v$ be the outputs at $v$ in the two runs with common tapes, and let $q_v=\Pr(O_v\ne O'_v)$. The two children of a node react to the past, so the costs seen by an inner copy do not follow a product law in general. The next lemma handles this by a comparison with the most likely paths.

\begin{lemma}[Most likely paths]\label{lem:modal}
For an inner node $v$ with children $L$ and $R$ we have $q_v\le\rho_v+2(q_L+q_R)$.
\end{lemma}

\begin{proof}
Condition on all tapes below $v$. Then $O_L=f(c)$ and $O'_L=f(c')$ for a fixed function $f$. Let $m_L$ be a most likely value of $f(c)$, with ties broken by a fixed rule, and let $\mu(\cdot)$ denote the distribution of $f(c)$. The conditional probability that $O_L=O'_L$ is $\sum_y\mu(y)^2\le\max_y\mu(y)=\mu(m_L)$. So the conditional probability of $O_L\ne m_L$ is at most that of $O_L\ne O'_L$, and averaging over the tapes gives $\Pr(O_L\ne m_L)\le q_L$. The same holds for $O'_L$, and for $R$ with a most likely path $m_R$. Hence, outside an event of probability at most $2(q_L+q_R)$, both runs have children with outputs $m_L$ and $m_R$.

Consider the reference runs, in which the copy at $v$ is run with tape $R_v$ on the costs $(c_t(m_L(t)),c_t(m_R(t)))_t$ and on $(c'_t(m_L(t)),c'_t(m_R(t)))_t$. Given the tapes below $v$, the paths $m_L$ and $m_R$ are fixed, and the cost pair of round $t$ is a function of $c_t$ alone. So these are two independent samples of a product law on $([0,1]^2)^T$, and they are independent of $R_v$. By Theorem~\ref{thm:two} the choices of the reference runs differ with probability at most $\rho_v$. If they agree and both children have outputs $m_L$ and $m_R$ in both runs, then the actual runs coincide with the reference runs and $O_v=O'_v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:n}]
Take $\rho_v=\rho/N^2$ at every inner node. Leaves have $q_v=0$. By Lemma~\ref{lem:modal} and induction, a node with $i$ levels of inner nodes from itself to the leaves has $q_v\le\frac\rho{N^2}(1+4+\dots+4^{i-1})$. So
\[
q_{\mathrm{root}}\le\frac\rho{N^2}\cdot\frac{4^K-1}3<\frac\rho3 .
\]
By Lemma~\ref{lem:treeregret} the regret is at most $K\,C(N^2/\rho)^4\sqrt T=C\,K\,N^8\rho^{-4}\sqrt T$. Here $K\le\log_2(2n)$ and $N^8\le2^8n^8$.
\end{proof}

\begin{remark}\label{rem:levels}
The factor $\log_2(2n)$ can be removed by a choice of $\rho_v$ that depends on the depth. Take $\rho_v=\rho\,4^{-k}2^{-(K-k)}$ at depth $k$, $0\le k<K$. There are at most $2^k$ nodes at depth $k$, and unrolling Lemma~\ref{lem:modal} gives them total weight $4^k$. Hence $q_{\mathrm{root}}\le\sum_{k<K}4^k\rho\,4^{-k}2^{-(K-k)}<\rho$. The regret is at most
\[
C\rho^{-4}\sqrt T\sum_{k<K}4^{4k}2^{4(K-k)}=C\rho^{-4}\sqrt T\,2^{4K}\sum_{k<K}2^{4k}\le\frac{C}{15}\,N^8\rho^{-4}\sqrt T\le18\,C\,n^8\rho^{-4}\sqrt T .
\]
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:theta}]
The upper bound is Theorem~\ref{thm:n}. The lower bound is classical (see~\cite{cbl}) and does not use replicability: let the cost vector of each round be $(1,0,\dots,0)$ or $(0,1,\dots,1)$ with probability $\frac12$ each, independently. Every learner has expected cost $T/2$, and the better of the experts $1$ and $2$ has expected cost $T/2-\frac12\E|S_T|$, where $S_T$ is a sum of $T$ independent fair signs. By Khintchine's inequality $\E|S_T|\ge\sqrt{T/2}$. So the expected regret over the random sequence is at least $\sqrt T/(2\sqrt2)$, and some fixed sequence has at least this regret.
\end{proof}

\section{Discussion}

For fixed $n$ and $\rho$ the optimal rate in $T$ is $\sqrt T$, as it is without the requirement of replicability. This answers the question of~\cite{src} by its second alternative, for every fixed number of experts, for known horizons and in the asymptotic sense described in the introduction.

The dependence on $\rho$ and $n$ is not tight. The factor $\rho^{-4}$ comes from $H\sim\sqrt T/(\zeta\kappa\rho)$ with $\zeta\sim\rho$ and $\kappa\sim\rho^2$: one factor $\rho^{-1}$ is the usual price for a threshold that is blurred at scale $\rho^{-1}\sqrt T$, one comes from the ratio between the penalties and the width, and two come from the slow growth of the widths, which keeps the squared increments in~\eqref{eq:err} under control. The factor $n^8$ comes from running the two-expert learner with parameter $\rho/N^2$ in a binary tree. The bound of~\cite{eff} avoids the tree and has a polylogarithmic dependence on $n$, with factors $\log T$. It is open whether one learner can combine a polylogarithmic dependence on $n$ with the strict rate $\sqrt T$.

The proof uses the independence of the rounds in one place: after a redraw, the clock restarts, and the future of the two samples is independent of the event that the runs have agreed so far. For cost distributions that are dependent across rounds this step does not apply.

\section*{Use of AI}

The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{src} S.~Ahmadi, S.~Bhandari, A.~Blum. Replicable online learning. arXiv:2411.13730 (2024).
\bibitem{srcconf} S.~Ahmadi, S.~Bhandari, A.~Blum. Replicable online learning. Advances in Neural Information Processing Systems (NeurIPS), 2025.
\bibitem{eff} X.~Li. Efficient replicable prediction with expert advice. Zenodo, version 2 (record 25108105), 12 December 2026; see doi:10.5281/zenodo.24769537.
\bibitem{near} J.~Prajapati. Near-square-root regret for adversarially replicable experts. Manuscript, 22 October 2026. \url{https://github.com/infinityscroll/replicable-online-learning}.
\bibitem{sep} J.~Prajapati. Separating iid and time-varying replication in online learning. Manuscript, 26 October 2026. \url{https://github.com/infinityscroll/replicable-online-learning}.
\bibitem{ilps} R.~Impagliazzo, R.~Lei, T.~Pitassi, J.~Sorrell. Reproducibility in learning. Proc.\ 54th ACM Symposium on Theory of Computing (STOC), 2022.
\bibitem{cover} T.~M.~Cover. Behavior of sequential predictors of binary sequences. Trans.\ Fourth Prague Conference on Information Theory, Statistical Decision Functions, Random Processes (1965), Prague, 1967.
\bibitem{hoeff} W.~Hoeffding. Probability inequalities for sums of bounded random variables. J.\ Amer.\ Statist.\ Assoc.\ 58 (1963).
\bibitem{cbl} N.~Cesa-Bianchi, G.~Lugosi. Prediction, Learning, and Games. Cambridge University Press, 2006.
\end{thebibliography}
\end{document}